\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,margin=1.06in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Stable Gaussian projections and adaptive linear measurements},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\st}{\mathsf{St}}

\allowdisplaybreaks[1]
\begin{document}
\title{Stable Gaussian projections and\\adaptive linear measurements}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\thispagestyle{plain}
\begin{abstract}
A direction fitted to a cloud of independent Gaussian points can produce
a decidedly non-Gaussian histogram. We ask which joint laws can be fitted
in a fixed number of orthogonal directions when dimension and sample size
grow proportionally. Two restrictions give exactly the same region in
quadratic Wasserstein distance. One permits the entire matrix but requires
the fitted frame to be stable under small Gaussian perturbations. The other
permits arbitrary measurable computation on $o(nd)$ adaptive scalar linear
measurements of the $n$ by $d$ matrix.
A sequence of matrix bounds on prediction errors describes this region.
Every fixed target in it can be approximated to fixed accuracy by a stable
algorithm using a constant number of matrix products. We also characterize
the region at a fixed round budget. On one fitted axis, consider
the average absolute projection on the most extreme small fraction
of the sample. Either restriction retains exactly $2\sqrt2/3$ of
the first correction to the unrestricted optimum. An explicit
three-component Gaussian law witnesses the separation. The theorems are
proved in Lean, apart from one operation count.
\end{abstract}
\section{Which distributions can a fit produce?}

A plot of two fitted scores can show structure even in pure noise.
How much freedom do we really have in choosing that plot? Suppose one
analyst can study the entire sample but must produce nearly the same
axes after a small random perturbation. A second can choose arbitrarily
sensitive axes but must learn about the sample through a limited number
of linear measurements. We show that they have the same choices of joint
distribution. A third analyst with neither restriction can do strictly more.

Let $X$ be an $n$ by $d$ matrix of independent standard normal entries,
with $n,d\to\infty$ and $u_n=\sqrt{d/n}\to u\in(0,\infty)$. Fix $r\ge1$.
A measurable procedure returns $Q\in\st(d,r)$, that is, $Q^\top Q=I_r$.
Its fitted law $\widehat\mu_Q$ gives mass $1/n$ to each row of $XQ$.
We use quadratic Wasserstein distance $W_2$, the least root mean square
Euclidean error over couplings. This choice sees a single observation of
size $\sqrt n$. For example, fitting the first axis to the first row
places asymptotically $u^2$ units of second moment on that observation.

\lead{Two experiments.}
An independent seed $\omega$ is allowed throughout. In the first
experiment we require
\begin{equation}\label{eq:NS}
 \lim_{\rho\uparrow1}\limsup_{n\to\infty}
 \E\big\|Q(X,\omega)-Q(\rho X+\sqrt{1-\rho^2}\,X',\omega)\big\|_F^2=0 ,
\end{equation}
where $X'$ is an independent copy. This is stability of the ordered
frame. Even choosing its sign by the sign of $X_{11}$ is allowed.
In the second experiment each answer is the exact real number
$\tr(A^\top X)$ for a matrix $A$ chosen from the seed and previous
answers. The number of answers has a deterministic bound $o(nd)$.
Processing is unrestricted apart from measurability. In both experiments
we evaluate the fitted law after the procedure has returned its frame.

\lead{One prediction problem.}
Choose a finite deterministic schedule
$0=S_0\preceq S_1\preceq\cdots\preceq S_J=I_r$
in positive semidefinite order. Let $g_j$ be independent centered
Gaussian vectors with covariances $S_j-S_{j-1}$ and write $Z=\sum_jg_j$.
Let $\cF_j$ record the first $j$ increments and an independent atomless
seed available at time zero. For column vectors put $M(V)=\E VV^\top$.
Choose a square-integrable $\cF_J$-measurable displacement $D$ satisfying
\begin{equation}\label{eq:delay}
 M(D)\preceq I,\qquad
 M(D-\E[D\mid\cF_{j-1}])\preceq I-S_j\qquad(1\le j\le J).
\end{equation}
Denote by $\cL_r(u)$ the $W_2$ closure over all these choices of
\begin{equation}\label{eq:output}
                         \Law(Z+uD).
\end{equation}
The error is measured \emph{before} seeing $g_j$, against the covariance
remaining \emph{after} that step. The last step therefore requires perfect
prediction. Covariance increments need not commute.

\begin{theorem}[Equality of the restricted regions]\label{th:main}
In either experiment,
$\dist_{W_2}(\widehat\mu_Q,\cL_r(u))\to0$ in probability.
For each fixed $\eps>0$, some $c>0$ gives
\[
  \PP\{\dist_{W_2}(\widehat\mu_Q,\cL_r(u))>\eps\}\le e^{-cd}
\]
for all large dimensions and every procedure using at most $cnd$
adaptive scalar linear measurements.

Conversely, for each $\nu\in\cL_r(u)$ and each $\eps>0$, a deterministic
procedure in both classes achieves $W_2(\widehat\mu_Q,\nu)<\eps$ with
probability tending to one. It uses a constant number of products by $X$
and $X^\top$, and $O(nd)$ real operations. On a set of probability
tending to one it is $O(d^{-1/2})$-Lipschitz in Frobenius norm.
Constants may depend on the target, accuracy, rank and limiting ratio.
\end{theorem}

Thus equality concerns fixed-accuracy attainability for every tolerance.
The stability bound may deteriorate as the tolerance decreases.
There is no general time lower bound for polynomial-time computation.
Each product by $X$ or $X^\top$ costs $n$ or $d$ scalar measurements
per column, respectively.

\begin{theorem}[Rounds]\label{th:rounds}
A round requests $XV$, then $X^\top H$ using the reply, with arbitrary
memory and processing. Either request may be empty. For a fixed number
$m\ge1$ of rounds define $\cL_{r,m}(u)$ by the same closure with
$J=m+1$ and the stronger total bound $M(D)\preceq I-S_1$.
For widths $o(d)$ per request the distance to $\cL_{r,m}(u)$ tends to
zero in probability. The converse construction of Theorem~\ref{th:main}
for this region takes $m$ rounds of width at most $r$ per request.
\end{theorem}

\lead{An example.}
For $r=1$ and one round choose $S_1=t$ and
$D=\sqrt{1-t}\,\operatorname{sign}(g_1)$ for $0<t<1$.
Both residual inequalities and the total bound hold. Take a fixed unit
$v$, observe $z=Xv$, request $X^\top\operatorname{sign}(z)/\sqrt n$,
and normalize its component orthogonal to $v$ to obtain $w$.
Return $\sqrt t\,v+\sqrt{1-t}\,w$. The conditional Gaussian calculation
below gives the limiting law
\[
 \sqrt t\,G+\sqrt{1-t}\,G'+u\sqrt{1-t}\,\operatorname{sign}(G)
\]
for independent standard normals $G,G'$. Smoothing the sign gives the
Lipschitz implementation to fixed accuracy.

\lead{A strict loss.}
For one axis let $F_p$ be $\sqrt p$ times the average magnitude on the
largest fraction $p$ in absolute value, splitting ties or fractional
observations. Write $H_p=p\log(1/p)$, with natural logarithms.
Let $\cU_r(u)$ consist of the fixed laws that can be fitted to every
fixed positive accuracy with probability tending to one using unrestricted
frames along the given sequence.
\begin{theorem}[Sparse extremes]\label{th:sparse}
For every $u>0$, as $p\downarrow0$,
\[
 \sup_{\mu\in\cU_1(u)}F_p(\mu)=u+(1+o(1))\sqrt{H_p},\qquad
 \sup_{\mu\in\cL_1(u)}F_p(\mu)=u+(2\sqrt2/3+o(1))\sqrt{H_p}.
\]
For the sample statements fix any $\delta>0$, then any sufficiently
small fixed $p$, and let the dimensions grow. With probability tending
to one the unrestricted sample maximum differs from $u+\sqrt{H_p}$ by
at most $\delta\sqrt{H_p}$. For each sequence of restricted procedures
specified before observing the sample, the fitted score is at most
$u+(2\sqrt2/3+\delta)\sqrt{H_p}$ with probability tending to one.
For each such tolerance and $p$ a sequence in both classes achieves
at least $u+(2\sqrt2/3-\delta)\sqrt{H_p}$ with probability tending
to one.

Proposition~\ref{prop:fit} gives explicit separating
laws, mixtures of three unit-variance normals with means $0$ and
$\pm (u+\beta\sqrt{H_p})/\sqrt p$ and weights $1-p,p/2,p/2$, for
$2\sqrt2/3<\beta<1$ and sufficiently small $p$.
For every fixed $r\ge1$, $\cL_r(u)\subsetneq\cU_r(u)$.
\end{theorem}

The order of choices matters. If a procedure could be selected after
seeing the data, the constant procedures alone would supply every frame.

\lead{Prior results.}
\citet{mz} developed a stochastic control description for projections
found by incremental approximate message passing, including several
directions. For one direction \citet{hss} obtain sharp Lipschitz
thresholds. Their Theorem~6.1 and Remark~6.2 give the spherical $W_2$
limit description, while their Theorem~1.13 gives simultaneous confinement
in orders below two. Our stability assumption permits discontinuities and
random overlaps. We need confinement in order two even when an empirical
sequence has no $W_2$ limit. The proof uses a branching argument, related
to \citet{hs} and \citet{hss}, with one comparison for the whole matrix
of fitted scores.

In the binary perceptron \citet{zsc} use prediction errors and delayed
constructions, and \citet{zsq} establish a common threshold for queries
and noise sensitivity. We use their general simulation theorem for the
scalar-to-product step. Here the common object is an entire region of
joint laws for spherical frames. We give its finite-round refinement
and a score separating it from unrestricted fitting. The factor
$2\sqrt2/3$ also occurs for online large-average submatrices of an iid
Gaussian matrix \citep{bgg}. Our unrestricted search concerns principal
blocks of a dependent Gram matrix.
For related overlap estimates with sparse signs in spiked Wishart models,
see \citet[Section~5 and Appendix~N]{perry}.

\citet{full} treats unrestricted fitting, including marks and hidden
directions. Section~\ref{sec:prices} compares the two tests for a law.
The restricted theorems and the strict gap have proofs independent of
that paper's pressure formula.

\lead{Proof outline.}
Section~\ref{sec:common} handles second moments lost in weak limits.
Sections~\ref{sec:construction} and~\ref{sec:products} turn prediction
into products and extract a prediction problem from an arbitrary transcript.
For stability we first find a branching family of simultaneous fits
(Section~\ref{sec:stability}). A Gaussian comparison supplies one
displacement for all leaves (Section~\ref{sec:rotation}). Averaging
within nodes turns it into predictors (Section~\ref{sec:tree}).
Section~\ref{sec:sparse} proves the separation.

\section{Prediction under weak convergence}\label{sec:common}

We use three observations about \eqref{eq:delay}.

\lead{Additional information.}
We may keep auxiliary marks along a path if each new Gaussian increment
is independent of the preceding marks and increments. Any available
predictor suffices for a residual bound, by orthogonal projection tested
in every direction. To use such a path in \eqref{eq:delay}, draw its marks
by their successive conditional distributions using fresh uniforms, all
made available at time zero. We use ordinary Borel spaces throughout.
Independence of the next increment gives the required joint law by
induction. The last mark may include $D$. The extra information can only
decrease the residual matrices.

\lead{Small violations.}
Allow additive errors $\eta I$ on the right of all inequalities in
\eqref{eq:delay}, $0\le\eta\le1$. Divide the schedule by $1+\eta$ and the
increments and displacement by $\sqrt{1+\eta}$. Append an independent
Gaussian increment of covariance $\eta I/(1+\eta)$. The last predictor
now knows the displacement exactly, and all bounds hold. Coupling on
this same space changes \eqref{eq:output} in $W_2$ by at most
$C_{r,u}\sqrt\eta$, by the triangle inequality and $\E\|D\|^2\le 2r$.
We use this adjustment only when adding a step is allowed.

\begin{lemma}[Escaping second moment]\label{lem:escape}
Suppose $\mu_l\Rightarrow\mu$ and
$\int yy^\top\dd\mu_l\to\int yy^\top\dd\mu+\Lambda$.
Suppose $\mu$ has the representation \eqref{eq:output}, with
\eqref{eq:delay} valid up to $\eta I$ even after adding
$\Lambda/u^2$ to $M(D)$ in the total bound. Then
\[
 \limsup_l\dist_{W_2}(\mu_l,\cL_r(u))\le C_{r,u}\sqrt\eta .
\]
For $m$ rounds the analogous conclusion with zero right side holds for
$\eta=0$ and the stronger total bound, with $J=m+1$.
\end{lemma}
\begin{proof}
We have $\Lambda\succeq0$ by lower semicontinuity in every direction.
Choose radii going to infinity slowly enough that the laws conditioned
inside the balls converge to $\mu$ in $W_2$, and the unnormalized
outside second moments converge to $\Lambda$. Indeed use successive
continuity radii, at which the inside laws have bounded support and the
inside moments converge. Write $p_l$ for the outside probability. With
probability $1-p_l$ use the given representation. Otherwise draw an
outside observation $y$ independently at time zero and use $D_l=y/u$.
This adds at most $\Lambda/u^2+o(1)I$ to the total bound in matrix
order, and the residual errors only decrease. The extra $Z$ on the rare
branch costs at most $\sqrt{rp_l}$ in $W_2$. The small-violation argument
gives the conclusion.

For a fixed round budget set $A=\Lambda/u^2$ and let $A_l$ be the
unnormalized second moment of $y/u$ on the outside branch. Replace $y/u$
there by $A^{1/2}(A_l^\dagger)^{1/2}y/u$, using the Moore--Penrose
inverse. Its contribution is at most $A$ and the extra mean square change
before multiplying by $u^2$ is at most $\|A_l^{1/2}-A^{1/2}\|_F^2$.
Indeed the two square roots in this difference can be projected on the
right onto the range of $A_l$. This modification uses no further round.
\end{proof}

In both converses a Gaussian part $Z_l$ converges with its second moment,
whereas the displacements $D_l$ have bounded second moment and converge
jointly with $Z_l$ only weakly. In this situation all cross moments
converge. Truncate $Z_l$ using uniform integrability of $\|Z_l\|^2$
and Cauchy--Schwarz, then truncate $D_l$ in first moment. Thus if
$Z_l+u_l D_l$ loses $\Lambda$ in the limit, $u_l\to u$, the displacement
loses exactly $\Lambda/u^2$. A perturbation vanishing in mean square does
not affect this calculation.

\section{Producing a prescribed law}\label{sec:construction}

We give the algorithm first. Regard $D^\top$ as a row of $r$ vectors
in real $L^2$. Products of the form $B^\top B$ for such rows are Gram
matrices. Put $L_j=(S_j-S_{j-1})^{1/2}$.

\subsection{A predictable orthogonal decomposition}

Adjoin an auxiliary finite-dimensional Euclidean space available initially.
Complete $D^\top$ to a row $\bar D$ of Gram $I$ in this direct sum, using
extra components of Gram $I-M(D)$. If $P_{j-1}$ is projection onto the
space available before step $j$, including the auxiliary space, then
\[
             \bar D^\top P_{j-1}\bar D\succeq S_j.
\]
We claim there are mutually orthonormal blocks $h_j$ of $r$ columns each,
available before step $j$, such that
\begin{equation}\label{eq:build}
          h_j^\top\bar D=L_j,\qquad \bar D=\sum_j h_j L_j .
\end{equation}
Process the rows $\ell$ of the $L_j$ in order. Keep the same
available space throughout a block. Project $P_{j-1}\bar D$ off all
previously chosen unit vectors, including those in the current block,
to obtain $B$. Each previous vector removed the Gram of its own row.
Thus $B^\top B$ dominates the sum of $\ell^\top\ell$ for the remaining
rows of this block, including the current row. In particular
$Bx\mapsto\ell x$ is well defined and has norm at most one, even if
$B$ has a kernel. Its representing vector in the range of $B$ has norm
at most one. Extend it to unit length by adding a vector available at
time zero orthogonal to that range and to all previous vectors. There
is room because the seed admits infinitely many disjoint events of
positive probability. The resulting vector has cross product $\ell$
against $\bar D$. Summing the captured Grams gives $I$ and leaves
zero residual, as claimed.

For $m$ rounds start instead with completed Gram $I-S_1$.
Reserve $h_1$ entirely in unused auxiliary dimensions, orthogonal to
$\bar D$. Start the construction at $j=2$ with available Gram at
least $S_j-S_1$. Both identities in \eqref{eq:build} then use only
$j\ge2$. In either construction write $h_j=(a_j,f_j)$ for the function
and auxiliary components. Orthogonalize the functions in chronological
order, keeping only new independent directions at each step. Thus
\begin{equation}\label{eq:triangular}
 a_j=\sum_{k\le j}b_k C_{kj},\qquad
 C^\top C+f^\top f=I_{Jr},\qquad D^\top=\sum_j a_j L_j ,
\end{equation}
where $f$ concatenates the $f_j$, $C$ is block upper triangular,
and the $b_k$ together are orthonormal functions. Each $b_k$ contains
at most $r$ functions of the seed and increments strictly before $k$.
In the round-constrained case $b_1$ is empty.

Use a uniform initial seed. Approximate this finite list of functions
in $L^2$ by bounded Lipschitz piecewise affine functions of the same
arguments. This follows by compact approximation and piecewise linear
interpolation, also for singular laws. Reorthogonalizing in order gives
an arbitrarily close orthonormal list of the same kind, by continuity
of Gram--Schmidt at an orthonormal list. Keep $C,f$ fixed and use the
resulting functions in \eqref{eq:triangular}. This changes the target
law by arbitrarily little in $W_2$. In what follows $a_j,b_j,D$ refer
to this approximating list.

\subsection{Alternating products}

Use a deterministic right orthonormal block $F$ of width the auxiliary
dimension and an independent seed per row. Write $\operatorname{qr}(A)$
for the thin orthonormal factor with positive triangular diagonal, and
$\Pi$ for orthogonal projection onto the indicated columns. At step $j$
perform the following operations, omitting empty blocks.
\begin{enumerate}
\item Evaluate $b_j$ row by row using the seeds and the previous computed
increments, giving $T_j$. Form
\[
 B_j=\operatorname{qr}((I-\Pi_{B_{<j}})T_j/\sqrt n),\qquad
 V_j=\operatorname{qr}((I-\Pi_{F,V_{<j}})X^\top B_j/\sqrt d).
\]
\item Form $U_j=F f_j+\sum_{k\le j}V_k C_{kj}$. If $j<J$, use
the array
\[
          X U_j L_j-\sqrt d\sum_{k\le j} B_k C_{kj}L_j
\]
as the computed increment for this step.
\end{enumerate}
Return $Q=\sum_j U_jL_j$. On any rank failure return a fixed frame.
By \eqref{eq:triangular} the $U_j$ concatenate to orthonormal columns,
so $Q^\top Q=\sum_jL_j^\top L_j=I$. For $m$ rounds the first transpose
request is empty. Each forward request at $j$ is followed by the
transpose request at $j+1$, ending with $j+1=m+1$.

\lead{Conditional sampling.}
Once $XV$ and $X^\top B$ have been revealed on orthonormal blocks,
the unseen part has the conditional law
\begin{equation}\label{eq:unseen}
          (I-\Pi_B)\widetilde X(I-\Pi_V)
\end{equation}
for an independent standard Gaussian array. This remains valid for
adaptive blocks chosen before their replies. For the induction, condition
on the history, resolve the remaining Gaussian matrix into independent
coordinates in orthonormal bases starting with the requested new
directions, and discard the coordinates just observed. The other three
blocks of the matrix are already determined.

For analysis reveal $XF=G_0$ and each full $XV_j$ as it becomes
available. Earlier transpose replies lie in the already revealed right
span. The projected transpose at stage $j$ therefore has fresh independent
Gaussian columns in the remaining right space before normalization.
Its triangular factor after normalization tends to identity. Applying
\eqref{eq:unseen} again gives
\[
         XV_j=\sqrt d\, B_j+G_j+o_p(\sqrt n)
\]
in Frobenius norm, with $G_j$ independent standard arrays independent
also of $G_0$ and the seeds. Indeed the part along $B_j$ has coefficient
$\sqrt d$ times the transpose of that triangular factor, the earlier
left coefficients vanish, and removing finitely many known left
directions from a fresh Gaussian costs $O_p(1)$.

The arrays $(G_0 f_j+\sum_{k\le j}G_k C_{kj})L_j$ are precisely
independent Gaussian increments with the desired row covariances by
\eqref{eq:triangular}. Inductively the computed increments differ from
these by $o_p(\sqrt n)$ in Frobenius norm. At each step the Lipschitz
row functions therefore differ by $o_p(\sqrt n)$ from their ideal arrays.
The latter, divided by $\sqrt n$, have joint Gram tending to identity by
the law of large numbers, so projection and QR change the normalized
arrays by $o_p(1)$. This proves the induction and shows that the fallback
probability vanishes. Summing the forward formulas, including the last
one for analysis, now gives $XQ$ within $o_p(\sqrt n)$ of an iid array
of rows $Z^\top+u D^\top$. Empirical convergence in $W_2$ follows.

\lead{Stability and cost.}
Work on the event of a fixed upper bound on $\|X\|_{\op}/\sqrt n$
and fixed positive lower bounds on the singular values of all normalized
QR inputs. This event has probability tending to one for suitable bounds.
Measure row arrays in Frobenius norm divided by $\sqrt n$ and orthonormal
blocks in ordinary Frobenius norm. A forward step changes by at most a
constant times the block change plus $O(\|\Delta X\|_F/\sqrt n)$.
The normalized transpose step has the same bound with $\sqrt d$.
Projection, the fixed row functions and thin QR have bounded Lipschitz
constants on this event, the last by Cholesky recursion on normalized
Grams with spectra in a compact subset of $(0,\infty)$. Comparing two
successful runs with identical seeds gives Lipschitz constant
$O(1/\sqrt d)$ for the frame. Fix the seeds by averaging the joint
failure probability for this event and the requested accuracy in each
dimension. The arithmetic bound counts comparisons and square roots and
allows fixed real constants and the chosen row seeds.

To see \eqref{eq:NS}, extend the successful-set map into Euclidean
space by Kirszbraun's theorem. Its squared derivative norm summed over
output coordinates is at most $dr\,O(1/d)=O(1)$ almost everywhere.
For correlated Gaussian inputs the expected squared difference of the
extension is at most twice $1-\rho$ times the expected squared derivative
norm, by Hermite expansion and $1-\rho^k\le k(1-\rho)$.
On failure of either good event use the bound $4r$ for the actual frames.
Approximation before choosing the algorithm handles the closures in
both theorems.

\section{From adaptive measurements to prediction}\label{sec:products}

We first treat any sequence of $o(d)$ products, counting individual
columns. We will exclude even violation probabilities $\exp(-o(d))$
along a subsequence. The argument also gives the exact round bound.

\subsection{A description of the transcript}

Use $m$ rounds of width at most $w$, $mw=o(d)$. Any sequential list
of $o(d)$ products can use $w=1$ and empty requests. Condition initially
on the seed. Supply extra information as follows.
Reveal $XV_1$ on an orthonormal basis of the first forward request,
padded to width $w$. At step $j$, orthogonalize the transpose request
against all earlier left blocks and pad to a block $B_j$ of width $w$.
Reveal $X^\top B_j$. Project it off the known right blocks and take its
polar factor as the first $w$ columns of $V_{j+1}$. Append the new
forward request orthogonalized against all these right columns, padding
its new part to $w$. For $j=m$ use the returned frame in place of that
request and pad its new part to $r$. Reveal $XV_{j+1}$. All completions
can use projected coordinate vectors. The padded procedure supplies
every requested answer.

Write $V=[V_1,\ldots,V_{m+1}]$, $Q=VL$, $L^\top L=I$, and denote the
block rows by $L_i$. Let $U_j$ be the first $w$ rows of $L_{j+1}$.
There are independent standard Gaussian arrays $G_i$ of the sizes of
$XV_i$ such that
\begin{equation}\label{eq:transcript}
 XQ=\sum_{i=1}^{m+1}(G_i L_i+u_n H_i)+E,\qquad
 H_1=0,\qquad H_{j+1}=\sqrt n\,B_j U_j .
\end{equation}
Here $B_j$ is fixed before $G_{j+1}$ and all later arrays are drawn.
In particular,
\begin{equation}\label{eq:orth}
       H_i^\top H_i/n\preceq L_i^\top L_i,\qquad
       H_i^\top H_k=0\quad(i\ne k).
\end{equation}
At any fixed tolerance $\epsilon>0$ the probability that
$\|E\|_F>\epsilon\sqrt n$ is at most $e^{-c_\epsilon d}$ for large $d$.

Indeed $XV_1=G_1$ and \eqref{eq:unseen} gives exactly
\[
   XV_{j+1}=B_j[T_j,0]+(I-\Pi_{B_{\le j}})G_{j+1}.
\]
Here $T_j$ is the positive square root of a standard Gaussian Gram with
$w$ columns and $d-\dim\operatorname{span}(V_{\le j})$ rows. All earlier
transpose replies lie in the earlier right span. Write $s=2mw+r=o(d)$.
By Gaussian length concentration and a quarter-net of size $\exp(O(w))$,
all $T_j$ are within any fixed positive multiple of $\sqrt d$ of
$\sqrt d\, I$ in operator norm, with exponentially small failure
probability. The combined error has the same bound by block
orthogonality. In the basis of the left blocks the removed projections
form a staircase of independent standard normal coefficients and zeros.
Each new set of coefficients is a projection of fresh Gaussian columns
onto an orthonormal family already known. For fixed unit vectors on
either side the resulting bilinear form has variance at most one.
Two quarter-nets of total size $\exp(O(s))$ give the same operator
error bound for the entire staircase. Use $\|L\|_F=\sqrt r$ to conclude.
This avoids adding errors over a growing number of replies.

\subsection{Why choosing the coefficients last does not help}

Suppose there is a violation at some fixed distance with probability
$\exp(-o(d))$ along a subsequence. For fixed $m$ retain each index
separately. Otherwise fix a small $\eta>0$, isolate as singletons all
$i$ with $\tr(L_i^\top L_i)>\eta$, and greedily group the intervening
indices into consecutive groups of total trace at most $\eta$.
There are $O(1+r/\eta)$ groups since adjacent ordinary groups in one run
have combined trace exceeding $\eta$. Set
\[
 A_j=\sum_{i\text{ in }j} L_i^\top L_i,\qquad
 (g_j,h_j)=\left(\sum_{i\text{ in }j}G_i L_i,\
                 \sum_{i\text{ in }j}H_i\right)_{\text{uniform row}}^\top ,
\]
where the two row values use the same uniform row.

We may choose realizations on the violation events so that $\|E\|_F/\sqrt n
\to0$, the normalized Gram of $G=[G_i]_i$ tends to identity in operator
norm, and the following property holds in each joint weak limit of the
empirical $(g_j,h_j)$. Pass to subsequences with fixed group count and
singleton pattern and converging $A_j$, using $A_j$ also for their
limits. Then $g_j$ has law $\N(0,A_j)$ independent of all preceding
pairs. For a singleton it is independent of the preceding pairs and
$h_j$ jointly.

Here are details of this uniformity. Fix the cuts and coefficient
matrix in advance. For any bounded Lipschitz test of the past and $g_j$,
including $h_j$ in the past for a singleton, subtract its integral in
the $g_j$ slot against a fresh Gaussian of covariance $A_j$.
Conditional on the history before the first Gaussian block of the group,
the row differences are independent centered bounded variables.
This uses the timing of $B_j$ in \eqref{eq:transcript}. Conditional
Hoeffding bounds the probability of any fixed positive discrepancy by
$e^{-c n}$. The number of cuts is polynomial at fixed group count.
A fixed-mesh net of $L$ on the Stiefel manifold has log size $O_r(s)$
with a mesh-dependent constant. The sampled differences extend from
this net by the bound on $\|G\|_{\op}/\sqrt n$ and orthogonality of
the $B_j$, comparing coefficients on the same realized history.
For the integrated term use the same fresh standard Gaussian row for
the two coefficient choices. The normalized Gram bound itself follows
from a sphere net and Gaussian length concentration, again with
exponential tails at fixed tolerance. Thus finitely many tests at
fixed tolerances cost exponentially small failure probabilities.
Use a countable determining family and take tolerances to zero and test
counts to infinity sufficiently slowly. Intersecting with the violation
event is possible at each step. Tightness follows from the second moment
bounds, and continuity in $A_j$ gives the asserted identities in the limit.

Set $S_j=\sum_{k\le j}A_k$ and $D=\sum_j h_j$ in that limit.
Before an ordinary group
use $\sum_{k<j}h_k$ to predict $D$. By \eqref{eq:orth} and lower
semicontinuity its error matrix is at most
$I-S_{j-1}\preceq I-S_j+\eta I$. For a singleton use
$\sum_{k\le j}h_k$ before the draw, giving $I-S_j$ exactly.
These marks are available by the preceding independence identities.
The Gaussian sum converges with second moment by the Gram bound.
Take a further subsequence of convergent output second moments.
By Section~\ref{sec:common} and \eqref{eq:orth}, $M(D)+\Lambda/u^2
\preceq I$, where $\Lambda$ is the lost output moment.
For fixed rounds the right side improves to $I-S_1$ because $H_1=0$.
Lemma~\ref{lem:escape} now contradicts the violation, choosing $\eta$
small enough in the growing-round case. This proves Theorem~\ref{th:rounds}
and the claimed product bound.

\subsection{Arbitrary scalar measurements}

We use \citet[Theorem~10]{zsq}. Their size parameter is $d$, since
$n+d\le C_0d$ for fixed $C_0$ sufficiently large. For any sufficiently
small fixed $b>0$ and $k\le b^{5/2}d^2$ adaptive scalar measurements,
the theorem provides a product procedure on a standard Gaussian matrix
$\widetilde X$ using at most $2k/(b^{3/2}d)$ products. In a coupling,
its transcript, including the output, is the original transcript on $X$,
and
\[
 \PP\{\|X-\widetilde X\|_{\op}>C b^{1/8}\sqrt d\}
                      \le \exp(-c\sqrt b\, d).
\]
The result allows arbitrary measurable processing. For a randomized
strategy use its seed as an initial coin. Rowwise coupling for the common
output $Q$ bounds the change in fitted law by
$\sqrt{r/n}\,\|X-\widetilde X\|_{\op}$. Choose $b$ to make this smaller
than half the proposed violation distance on the good event.
For $k=o(nd)$ the number of products is $o(d)$, contradicting the
product bound if the violation has probability $\exp(-o(d))$.
Finally, failure of the asserted fixed-fraction exponential bound for
every $c>0$ would give just such a subsequence by taking $c\downarrow0$.

\section{Branching from a stable fit}\label{sec:stability}

Suppose a stable procedure violates confinement at distance $\epsilon$
with probability at least $\delta>0$ along a subsequence. Include in the
violation event a fixed upper bound on the empirical second moment,
reducing $\delta$ if necessary. This is possible by the Gaussian
operator norm bound. Record the pair consisting of the empirical law
in weak topology and its second moment matrix. These records lie in
a compact metric space on the event, by tightness and lower
semicontinuity. Outside it use a fixed dummy record.

A regular tree of depth $m$ has $b$ children at each internal node,
with root at depth zero. To each nonroot node attach an independent
standard Gaussian matrix. Each leaf uses the sum along its path
divided by $\sqrt m$. Two leaf matrices therefore have corresponding
entry correlation $p_j=j/m$ if the last common node is at depth $j$.

\begin{lemma}[One record and one overlap path]\label{lem:path}
For each $\eta>0$ there are a fixed depth $m$, a record $(\mu,\Sigma)$
in the closure of violating records and matrices
\[
       0\preceq R_0\preceq \cdots\preceq R_m=I,\qquad
                     \tr(R_j-R_{j-1})\le\eta\quad(j\ge1)
\]
with the following property on a subsequence. For each fixed $b\ge2$
and each fixed positive tolerance, with probability bounded below
away from zero all leaf records are actual violating records within
that tolerance of $(\mu,\Sigma)$ and every cross Gram
$Q_\alpha^\top Q_\gamma$ is within that tolerance of $R_j$ at the
corresponding common depth $j$. The lower bound may depend on $b$ and
the tolerance.
\end{lemma}

\begin{proof}
Choose $a>0$ with $4\sqrt r\,a\le\eta$. For the Hermite components
$Q_{[l]}$ in the input, with coefficients depending on the seed,
the expectation in \eqref{eq:NS} is
$2\sum_{l\ge1}(1-\rho^l)\E\|Q_{[l]}\|_F^2$.
Choosing first $\rho<1$ close to one and then a fixed degree $D$
large, the truncation $A$ has $\E\|Q-A\|_F^2<\delta a^2/8$.
Fix a seed in each dimension so the event of violation with
$\|Q-A\|_F\le a$ has probability at least $3\delta/4$.
For every such seed $\E\|A\|_F^2\le r$.

For one path write $X=m^{-1/2}\sum_{j=1}^m G_j$ and
$\mathcal H_j=\sigma(G_1,\ldots,G_j)$, with trivial $\mathcal H_0$.
Let $A^{(-j)}$ be the expectation of $A$ given all blocks except $G_j$.
Gaussian Poincar\'e in the $j$th block and the Hermite derivative
identity give $\E\|A-A^{(-j)}\|_F^2\le Dr/m$.
Gaussian hypercontractivity applied entrywise and the triangle
inequality in $L^2$ for the squared entries give fourth moment at
most $9^D(Dr/m)^2$. Fix $m$ large enough that the event
\[
 \{\text{violation},\quad \|Q-A\|_F\le a,\quad
                 \max_j\|A-A^{(-j)}\|_F\le a\}
\]
has probability at least $\delta/2$. Call its indicator the bit.
The cost of the polynomial approximation was incurred only once.

\lead{Coordinates at a node.}
In decreasing eigenvalue order take a measurable orthonormal
eigenbasis of $K_j=\E[QQ^\top+AA^\top\mid\mathcal H_j]$.
Let $P_{j,L}$ project onto its first $L$ directions, or all if fewer.
Record the coordinates of $Q$ in this basis as a sequence $Y_j$ of
$r$-dimensional rows padded by zeros. The basis is shared at each node,
and
\begin{equation}\label{eq:tailK}
 \|(I-P_{j,L})K_j(I-P_{j,L})\|_{\op}
                 \le \tr K_j/(L+1),\qquad \E\tr K_j\le 2r .
\end{equation}
For all fixed integer branching factors take a diagonal subsequence
giving joint weak limits of the coordinates, records, bits and leaf
overlaps. These live in compact products with the coordinate topology.
The single-leaf law is common to every branching factor. Write $y_j$
for the limiting coordinates. They have squared norm at most $r$ by
finite partial sums. Temporarily put $R_j=y_j^\top y_j$ on each leaf.
Three properties of this construction matter.

First, distinct leaves splitting after depth $j$ have limiting overlap
$y_{j,\alpha}^\top y_{j,\gamma}$ almost surely. Conditional independence
below the node gives
\[
 \E[\|Q_\alpha^\top(I-P_{j,L})Q_\gamma\|_F^2\mid\mathcal H_j]
                                      \le r\,\tr K_j/(L+1).
\]
The left side is the squared Frobenius norm of the tail compression
of $\E[QQ^\top\mid\mathcal H_j]$, whose trace is at most $r$.
Pass to the limit for fixed $L$ and then let $L$ increase.

Second, $R_m=I$ since $K_m$ has rank at most $2r$ and contains the
range of $Q$. To see $R_{j-1}\preceq R_j$, take a fixed unit vector $x$
and use
\[
 \|P_{j-1,L} Qx\|\le \|P_{j,M}Qx\|+
                  \|P_{j-1,L}(I-P_{j,M})Q\|_F .
\]
The last term has expected square at most $2rL/(M+1)$ by conditioning
at $j$ and using \eqref{eq:tailK}. Pass to the limit in the squared
positive part of the difference of the first two norms. Send $M$ to
infinity before $L$, and use a countable dense set of $x$.

Third, on the bit event, with $P=P_{j-1,M}$ and $P'=P_{j,L}$,
\[
          \|P' Q\|_F\le\|P Q\|_F+2a+\|P'(I-P)A^{(-j)}\|_F .
\]
Given $\mathcal H_j$ the second moment matrix of $A^{(-j)}$ is
unchanged by dropping $G_j$ from the conditioning and is bounded
above by $K_{j-1}$ by conditional Jensen. Thus the last term has
expected square at most $2rL/(M+1)$. Pass to the limit as above
multiplying the squared positive part by the bit. It follows that
$\|y_j\|_F\le\|y_{j-1}\|_F+2a$ on this event, giving the required
trace bound.

\lead{A common choice.}
For any continuous single-leaf function $f$ of the coordinates, record
and bit taking values in $[0,1]$, successive conditioning and Jensen
give $\E\prod_\alpha f_\alpha\ge(\E f)^{b^m}$, also in the limit.
This extends to Borel indicators by continuous approximation in marginal
$L^1$ and telescoping the product. Balls for the stronger $\ell^2$ norm
on the coordinates are Borel. In that separable norm topology together
with the record topology, choose a support point of the marginal
restricted to bit one satisfying the last two properties. Use its
record and Grams for the lemma. For every $b$ all leaves have bit one
and lie in any specified neighborhood of that point with positive
limiting probability. The first property then puts every limiting
overlap within the desired tolerance by taking a sufficiently small
norm ball. The open condition on just bits, records and overlaps
transfers back by weak convergence. This last step does not require
any convergence of infinite-dimensional norms.
\end{proof}

\section{One rotation for all the fitted columns}\label{sec:rotation}

We need a comparison that produces a single displacement satisfying
all the ensuing quadratic bounds. Denote Frobenius pairing by
$A:B=\tr(A^\top B)$. Here $s$ and $h$ are fixed positive integers,
$K$ is a fixed positive semidefinite $s$ by $s$ matrix, and the
matrices $X_*,G,H$ are independent standard Gaussian of sizes
$hn$ by $d$, $hn$ by $s$, and $d$ by $s$.

\begin{lemma}[Common rotation]\label{lem:rotation}
Let $\Omega_n$ be deterministic nonempty compact sets of pairs $(Q,Y)$
with $Q^\top Q=K$ and $\|Y\|_F\le C\sqrt n$. Suppose
$\min_{\Omega_n}\|X_*Q-Y\|_F/\sqrt n$ is below each fixed positive
tolerance with probability at least $\exp(-o(n))$. Then
\[
 \min_{(Q,Y)\in\Omega_n,\ U\in\st(hn,s)}
          \|G K^{1/2}-Y-U H^\top Q\|_F/\sqrt n
                         \longrightarrow 0
\]
in probability.
\end{lemma}

\begin{proof}
The primary minimum concentrates at scale $O(1/\sqrt n)$ by Gaussian
Lipschitz concentration. Its mean therefore tends to zero, as does
its second moment. We compare expected squared minima.

\lead{Distance energy.}
For $A$ of size $hn$ by $s$ and $D$ of size $s$ by $s$, let
\[
 e(A,D)=\min_{U\in\st(hn,s)}\frac{\|A-UD\|_F^2}{2n}
       =\frac{\|A\|_F^2+\|D\|_F^2-2\|AD^\top\|_*}{2n},
\]
where $\|\cdot\|_*$ is the nuclear norm. The identity follows by
singular value decomposition. Put $V=n\nabla_A e$, $W=n\nabla_D e$
where defined. Then
\begin{equation}\label{eq:gram}
      V^\top V=W^\top W\text{ almost everywhere},\qquad
             \nabla^2_{DD} e\preceq I/n\text{ distributionally}.
\end{equation}
When $D$ is invertible and $A$ has full rank the optimizing polar
factor $U$ of $AD^\top$ is unique and has range equal to that of $A$.
Consequently $V=A-UD$ and $W=-U^\top V$, proving the first assertion.
For the second subtract $\|D\|_F^2/(2n)$ to get a concave function of $D$.

\lead{Positive overlaps.}
Take a $\xi$-net in $\Omega_n$ for the sum of Frobenius distance in $Q$
and normalized Frobenius distance in $Y$. The net has size at most
$(C'/\xi)^{C'n}$ by volume comparison. We describe a random tilt on
its states. For any $\gamma>0$ and any initial weights independent
of the tilt, two conditionally independent draws from the reweighted
law satisfy
\begin{equation}\label{eq:positive}
 \PP\{\dist(Q_1^\top Q_2,[0,K])>\gamma\}\le\gamma,\qquad
               [0,K]=\{B:0\preceq B\preceq K\}.
\end{equation}
The expected maximum absolute log tilt is $O_{\gamma,\xi}(\sqrt n)$.

Indeed \citet[Theorem~1 and (1.1)]{positive} gives a random log tilt
on the real unit sphere making the probability of a scalar overlap
below $-\delta$ at most $\delta$, averaged over the tilt, uniformly in
dimension and the original measure. Conditional on its auxiliary
coefficients, the tilt is centered Gaussian of bounded pointwise
variance depending only on $\delta$. Apply this to finitely many maps
of the form
\[
       Q\ \mapsto\ (Qz)^{\otimes l}/\|Qz\|^l,\qquad
                          z\in\mathbb C^s,\quad l\ge1 ,
\]
taking real and imaginary parts together and using a fixed unit vector
for zero denominator. The scalar overlap has numerator
$\operatorname{Re}[(z^* Q_1^\top Q_2 z)^l]$.
A complex number with all powers having nonnegative real part is
nonnegative real, by considering the first multiple of its absolute
principal argument strictly above $\pi/2$ when the argument is nonzero.
Thus nonnegativity for every test forces the cross Gram to be symmetric
positive semidefinite. Its symmetric part is always at most $K$,
by expanding $(Q_1-Q_2)^\top(Q_1-Q_2)$. Compactness of the possible
cross Grams (their two-state block Gram is positive semidefinite)
gives finitely many tests with a uniform negative margin off the
$\gamma$-neighborhood. The denominators of detecting tests are fixed
and nonzero. Sum independent log tilts for these tests. Conditional on
all others the scalar bound applies to each test. Choose $\delta$
below the margin and with the sum of failure bounds at most $\gamma$.
The maximum estimate follows from the variance bound and net size.

\lead{Interpolation.}
At each net point set
\[
 A=\sqrt t\,X_*Q+\sqrt{1-t}\,G K^{1/2}-Y,\qquad
 D=\sqrt{1-t}\,H^\top Q,\qquad 0\le t\le1.
\]
Add to $A,D$ independent Gaussian arrays of entry variance
$\tau^2$, $0<\tau\le1$, shared across states and independent of all
other randomness. This ensures densities even for singular $K$.
Write $F(t)$ for $-1/(\beta n)$ times the expected log sum of
$\exp(-\beta n e(A,D)+\text{log tilt})$ over the net.
Use brackets for expectation including two independent draws from
these normalized weights. Put $B=Q_1^\top Q_2$.
In a common row the covariance derivatives across these states are
$B-K$ for $A$ and $-B$ for $D$. On one state the former vanishes
and the latter is $-K$. Gaussian differentiation gives, in integrated
form,
\begin{align}
 F'(t)\ \ge\ &-\frac{s\tr K}{2n}+
   \frac{\beta}{2n}\left\langle K:W_1^\top W_1
     -(K-B):V_1^\top V_2-B:W_1^\top W_2\right\rangle .
                                                        \label{eq:interp}
\end{align}
In detail, differentiating the log sum once in the fields gives
the weighted gradients of $e$. The next derivative contributes
the weighted Hessian and $-\beta n$ times the weighted covariance
of gradients. The Hessian term has the stated lower bound by
\eqref{eq:gram}, summing over the $s$ rows of $D$. The diagonal and
two-draw terms of the covariance give the three indicated pairings.
One can first mollify $e$ by a smooth compactly supported approximate
identity. The Hessian bound persists. Integrate in $t$ and remove the
mollification at fixed $n,\tau$, using the density at each state and
linear growth of the gradients.

Replace $B$ in \eqref{eq:interp} by its nearest point $B_*$ in
$[0,K]$. The error is $O(\beta\sqrt\gamma)$ by \eqref{eq:positive}
and Cauchy--Schwarz. Indeed $\|V\|_F/\sqrt n$ and $\|W\|_F/\sqrt n$
have uniformly bounded fourth moments even maximized over states,
by the Gaussian operator norm bounds. Symmetrize in the two draws,
using that the projection onto $[0,K]$ is unchanged by transposition.
By \eqref{eq:gram} the bracket becomes
\[
 \tfrac12\left\langle
   (K-B_*):(V_1-V_2)^\top(V_1-V_2)
   +B_*:(W_1-W_2)^\top(W_1-W_2)\right\rangle\ge0 .
\]
Integrate from zero to one. Removing the Gaussian shifts at the endpoints
costs $O(\tau)$ by the norm bounds. At time one the energy is the primary
squared distance divided by $2n$ before normalization of the distance,
and at zero it is its rotated counterpart. The log tilt cost tends to
zero as $n\to\infty$ at fixed $\xi,\beta,\gamma$.
Send $\gamma\downarrow0$, then $\beta\to\infty$ to remove the net
entropy error $O(\log(C'/\xi)/\beta)$. Finally take $\xi\downarrow0$.
Both expected normalized squared minima change by $O(\xi)$ on passing
to the net, by the same operator norm bounds. The primary expected
minimum therefore bounds the rotated one from above in the limit.
\end{proof}

\section{Turning the tree into predictors}\label{sec:tree}

Fix the record and path from Lemma~\ref{lem:path}, taking $\eta$ small.
Fix a branching factor $b$ for now. Write $N=b^m$, $s=rN$, and let
$K$ have blocks $R_{j(\alpha,\gamma)}$ indexed by leaves, where
$j(\alpha,\gamma)$ is the last common depth. This Gram is positive
semidefinite by summing the positive increments along common paths.
Write $h$ for the number of nonroot nodes. Stack their Gaussian matrices
as $X_*$ with $hn$ rows. Let $T_\alpha$ take an array of this height to
the sum of its $n$-row blocks on the path to $\alpha$ divided by $\sqrt m$.
Then $T_\alpha T_\alpha^\top=I_n$.

\lead{Lifting the fits.}
Let $Q$ concatenate the leaf frames. At each fixed tolerance the tree
event has positive lower limiting probability. Hence tolerances can
decrease sufficiently slowly that the event still has probability
$\exp(-o(n))$. There $Q^\top Q=K+o(1)$. Replace $Q$ by a matrix with
exact Gram $K$ at Frobenius cost $o(1)$ using an orthonormal completion
of its polar factor and continuity of the square root. Use the original
fitted rows $Y_\alpha$ in each leaf. Impose on $Y_\alpha$ only the
closed constraints that its empirical law and second moment matrix are
in the shrinking record neighborhood and satisfy the moment bound.
For $Q$ after replacement set
\[
       \widetilde Y_\alpha=X_*Q_\alpha+
                 T_\alpha^\top(Y_\alpha-T_\alpha X_*Q_\alpha).
\]
Then $T_\alpha\widetilde Y_\alpha=Y_\alpha$ and
$\|\widetilde Y-X_*Q\|_F=o(\sqrt n)$ on the event
$\|X_*\|_{\op}\le C_b\sqrt n$, whose complement is exponentially small.
The pairs $(Q,\widetilde Y)$ with exact Gram, the stated constraints
on $T_\alpha\widetilde Y_\alpha$ and a sufficiently large deterministic
bound on $\|\widetilde Y\|_F/\sqrt n$ form the compact set needed in
Lemma~\ref{lem:rotation}.

Apply that lemma and take measurable approximate minimizers, using a
countable dense set. With $G,H,U$ as there, put
\[
 Z_\alpha=T_\alpha(G K^{1/2})_\alpha,\qquad
 A=-U H^\top Q/u,\qquad D_\alpha=T_\alpha A_\alpha .
\]
The block convention is the same for all $s$-column matrices. Then
\begin{equation}\label{eq:dilation}
  \frac{\|Y-Z-uD\|_F}{\sqrt n}=o_p(1),\qquad
  \frac{A^\top A}{n}\preceq c_n K,\quad
      c_n=\frac{\|H\|_{\op}^2}{nu^2}\longrightarrow 1
                       \quad\text{in }L^1 .
\end{equation}
Here $s$ is fixed in the $n$ limit. The squared error also vanishes
in expectation by uniform fourth moment bounds for the normalized
norms. No separate choice of $Y$ for different directions is involved.

\lead{The node estimate.}
For a node $B$ at depth $j<m$, use the same letter for its set of
leaves. Put $\bar A_B=|B|^{-1}\sum_{\alpha\in B}A_\alpha$.
Let $T_B$ sum just the blocks on the path through this node, still
dividing by $\sqrt m$, and set $P_B=T_B\bar A_B$.
For every unit $x\in\R^r$ we claim
\begin{equation}\label{eq:node}
 \left(\frac1{n|B|}\sum_{\alpha\in B}
       \|(D_\alpha-P_B)x\|^2\right)^{1/2}
      \le\sqrt{c_n}\left(\sqrt{x^\top(I-R_j)x}+b^{-1/2}\right).
\end{equation}
Indeed split the difference into
$T_\alpha(A_\alpha-\bar A_B)x$ and $(T_\alpha-T_B)\bar A_B x$.
For the first, $T_\alpha$ is a contraction. The average squared norm
before applying it equals half the mean squared pairwise difference.
By \eqref{eq:dilation} each pair satisfies
\[
      \|(A_\alpha-A_\gamma)x\|^2/n
       \le 2c_n x^\top(I-R_{j(\alpha,\gamma)})x
       \le 2c_n x^\top(I-R_j)x .
\]
For the second term the suffix operator is a contraction supported on
the blocks in one child subtree. Each child is chosen by a fraction
$1/b$ of the leaves, and these supports are disjoint. Thus the average
squared norm is at most $\|\bar A_B x\|^2/b\le n c_n/b$.
The triangle inequality proves \eqref{eq:node}. The same contraction
on each uncentered column gives $\|D_\alpha x\|^2/n\le c_n$.

\lead{Fresh increments.}
The rows of $Z$ are independent Gaussian trees with covariance
$q_j=p_j R_j$ at common depth $j$. Indeed $G K^{1/2}$ has independent
rows of covariance $K$, and shared input blocks have total weight
$p_j$. Here $q_0=0$, $q_m=I$ and $q_j-q_{j-1}\succeq0$.
Realize each such row by independent node increments of these
covariances. This realization can be added by conditional sampling given
$Z$, preserving the joint law already constructed.

Sample a uniform row and leaf independently of everything else.
Record their path increments $g_1,\ldots,g_m$, the transposed row
$P_j$ of $P_B$ at each visited node, the terminal displacement $D_*$ and
output $Y_*$. Send $n$ to infinity at fixed $b$, then $b$ to infinity,
taking weak subsequences. The second moments are bounded by the record
constraints and \eqref{eq:dilation}--\eqref{eq:node}. In the limit,
$Y_*=Z_*+uD_*$ with $Z_*=\sum_jg_j$, and $Y_*$ has law $\mu$.
Its prelimit second moments tend to $\Sigma$, since every leaf meets
the same record constraints. Thus for
$\Lambda=\Sigma-\int yy^\top\dd\mu(y)$ we have
\begin{equation}\label{eq:treeerrors}
 M(D_*)+\Lambda/u^2\preceq I,\qquad
 M(D_*-P_j)\preceq I-R_j .
\end{equation}
The first bound uses the cross moment argument of
Section~\ref{sec:common}, and the second uses lower semicontinuity at
each limit.

The predictors could use the entire tree. Nevertheless in the limit
$g_{j+1}$ is independent of $g_1,\ldots,g_j,P_0,\ldots,P_j$.
For a bounded continuous test of the next increment, its average over
the $b$ children differs from its Gaussian mean in expected absolute
value by at most its sup norm divided by $\sqrt b$, by independence.
A bounded test of the listed past is constant across those children,
even if it depends on their future. Multiply the discrepancy by that
test, average over nodes and rows, then pass to the two limits.
This proves the claimed independence by product tests.

Use $S_j=q_j$ as the schedule. Before increment $j$ use $P_{j-1}$.
Since $q_j\preceq R_j\preceq R_{j-1}+\eta I$, the error bound in
\eqref{eq:treeerrors} is at most $I-q_j+\eta I$.
The additional-information argument gives a representation to which
Lemma~\ref{lem:escape} applies. There are deterministic violating laws
with records tending to $(\mu,\Sigma)$ by Lemma~\ref{lem:path}.
For small enough $\eta$ the resulting distance bound is strictly
below $\epsilon$, a contradiction. This finishes Theorem~\ref{th:main}.

\section{Which choices may depend on the test?}\label{sec:prices}

The delayed construction gives a useful comparison with unrestricted
fitting. A continuous schedule is a continuous increasing matrix path
$S$ on $[0,1]$ from zero to $I$. Let $B$ start at zero with continuous
Gaussian independent increments of covariance $\dd S$, and use its
natural filtration $\cF_t$ with an independent atomless initial seed.
One can always use trace time $\tr S_t=rt$. Flat intervals reveal
nothing. A price $K$ is a continuous increasing positive definite
matrix path. For a square-integrable terminal $D$ put
\begin{align*}
 V(S,K)&=\int_0^1 K_t:\dd S_t,\\
 C_{S,K}(D)&=K_0:M(D)+
        \int_0^1 M(D-\E[D\mid\cF_t]):\dd K_t,\\
 I_{S,K}(\nu)&=\inf\{C_{S,K}(D):\Law(B_1+uD)=\nu\}.
\end{align*}
Here increases are in matrix order. All integrals against matrix
increments use the trace pairing, entrywise in the Stieltjes integral.
Exact-law couplings exist for every $\nu$ of finite second moment by
drawing the target from the seed.

\begin{theorem}[One schedule]\label{th:prices}
For such a law $\nu$,
\[
 \nu\in\cL_r(u)
 \quad\Longleftrightarrow\quad
 \exists S\quad\forall K\qquad I_{S,K}(\nu)\le V(S,K).
\]
One sequence $D_l$ on that schedule with exact output law $\nu$
suffices, with $\limsup_l C_{S,K}(D_l)\le V(S,K)$ for each $K$.
\end{theorem}

For comparison, \citet[Section~3, Theorem~7 and Lemma~8]{full}
with constant mark gives
\[
 \nu\in\cU_r(u)
 \quad\Longleftrightarrow\quad
 \forall S\text{ piecewise linear}\quad\forall K\text{ compatible}
            \qquad I_{S,K}(\nu)\le V(S,K).
\]
Compatibility means $K_t^{-1}=C+\int_t^1\lambda(s)\,\dd S_s$ for
$C\succ0$ and a nonnegative nondecreasing scalar step function
$\lambda$. The infimum there is taken separately at each test.
The cited theorem describes weak limits, and its trimming lemma gives
quadratic Wasserstein approximation for each fixed target. Conversely,
fixed-accuracy fits give a weakly converging subsequence by diagonal
selection. This comparison is the only use here of the unrestricted
variational formula.

\begin{proof}[Proof of Theorem~\ref{th:prices}]
Take approximating finite schedules and interpolate each linearly in
trace time. Drop zero increments. At every time the previous endpoint
predictor from \eqref{eq:delay} has error at most $I-S_t$.
The paths are uniformly Lipschitz, so take a uniformly convergent
subsequence with limit $S$.

Fix a finite time grid. Record the Gaussian values at the grid times,
the conditional predictors of $D$ there and the terminal displacement.
All have bounded second moments. Along a weakly convergent subsequence
each next Gaussian increment remains independent of the past records
by the product test identities, with the limiting covariance.
The output law is $\nu$. Lower semicontinuity of squared errors in
each direction gives the total bound and every grid residual bound
$I-S_t$ in the limit. Simulate these records successively on the
limiting path using initial coins. The reproduced predictors are available
at the grid dates, so the actual conditional expectations do at least
as well. Taking grids of vanishing mesh gives a sequence of exact-law
displacements on $S$ with residual bounds at every time up to a uniform
$o(1)I$, by using the preceding grid predictor. Integration by parts
gives
\[
                 K_0:I+\int_0^1(I-S_t):\dd K_t=V(S,K),
\]
proving the assertion about one sequence and the forward implication.

Conversely suppose the price tests hold on $S$. Fix interior dates
$t_1<\dots<t_k$. Take all tuples of total and residual matrices
at these dates from exact-law displacements and add the product
positive semidefinite cone. This set is convex by mixing with a
revealed initial coin. Its closure contains the tuple
$(I,I-S_{t_1},\ldots,I-S_{t_k})$. Otherwise strict separation gives
positive semidefinite weights $A_0,\ldots,A_k$ for which the infimum
of weighted errors is strictly larger than the weighted bounds.
Start a price at $A_0+\epsilon I$ and increase it linearly by $A_i$
on a short interval immediately \emph{before} $t_i$. The residual
matrices decrease in time, so this cost dominates the weighted errors
for every displacement. The budget tends to the weighted bounds
as interval lengths and $\epsilon$ tend to zero, a contradiction.

Now take grids with vanishing mesh and approximate the desired tuple
with vanishing slack. Between grid points one may simulate Gaussian
bridges conditionally on the endpoints by independent coins. More
explicitly, sample the bridge on each interval at its right endpoint
using the increment and an initial coin, and retain the original
seed. This reproduces all predictors needed at the grid dates.
Use the previous date's predictor for the delayed bound, and zero
at the first step, at additional cost bounded by the largest covariance
increment in operator norm. Section~\ref{sec:common} removes the slack.
\end{proof}

\section{A distribution that requires full access}\label{sec:sparse}

For a real random variable $Y$ write
\[
 F_p(\Law(Y))=\sup \E SY,\qquad
 |S|=\1_A/\sqrt p,\qquad \PP(A)=p ,
\]
where the signs and the coupling are free. Sorting by absolute value
gives the statistic in Theorem~\ref{th:sparse}. The supremum is attained
by thresholding with randomized ties. Since $\E S^2=1$, transporting
the coupling shows that $F_p$ is $1$-Lipschitz in $W_2$.
Write $L=\log(1/p)$ and $H=H_p=pL$.

\subsection{How early the exceptional points must be known}

It suffices to bound the statistic on finite representations
\eqref{eq:output} in rank one. Embed the increments in a standard
Brownian motion $B$ in variance time, with the independent seed at
zero. Then $Z=B_1$ and
\begin{equation}\label{eq:brownian}
   \E D^2\le1,\qquad
   \E(D-\E[D\mid\cF_t])^2\le1-t\qquad(0\le t\le1)
\end{equation}
by using the preceding predictor within each interval. Attach the
maximizing $S$ for $Y=Z+uD$ using an extra independent initial coin
for ties. The event $A$ is then known at time one.

We may assume the score is at least $u$, since a displacement chosen
from the seed alone can achieve that much. Truncating a normal at
$\sqrt{2L}$ gives $\E |SZ|\le O(\sqrt H)$ uniformly over the choice
of $A$. Consequently
$\E(S-D)^2\le 2(1-\E SD)=O_u(\sqrt H)$.
Put $M_t=\PP(A\mid\cF_t)$ and $\dd\PP_*=\1_A\,\dd\PP/p$.
Conditional Cauchy--Schwarz gives, uniformly in $t$,
\[
 \E_* M_t=\E[M_t^2]/p
      \ge \E\big(\E[S\mid\cF_t]\big)^2
      \ge t-o(1).
\]
Indeed the terminal $S$ has unit second moment. Its prediction error
in root mean square is at most $\sqrt{1-t}+\|S-D\|_2$ by
\eqref{eq:brownian}.

Use the grid $t_i=i/k$ for $0\le i\le k$ and let $\tau$ be the first
grid time with $M_t\ge\delta$, taking $\tau=1$ if there is none.
For $0<\delta<1$,
\[
 \PP_*(\tau\le t_i)\ge t_i-\delta-o(1),\qquad
 \PP(\tau<1)\le p/\delta .
\]
The first bound uses $M_{t_i}\le\delta+\1_{\{\tau\le t_i\}}$.
For the second, sum the conditional probabilities of $A$ over first
hits before one. Hence $\E|S(B_1-B_\tau)|\le\sqrt{p/\delta}$ by
Cauchy--Schwarz and the conditional second moment at a grid stopping
time. For fixed $\xi>0$ the sum over this fixed grid of
$\E(|B_t|-(1+\xi)\sqrt{2Lt})_+^2$ is $o(H)$ by Gaussian tails.
Thus
\begin{align*}
 \E SZ&\le (1+\xi)\sqrt{2H}\,\E_*\sqrt\tau+o(\sqrt H),\\
 \E_*\sqrt\tau
   &=\sum_{i<k}(\sqrt{t_{i+1}}-\sqrt{t_i})\PP_*(\tau>t_i)
      \le \frac1k\sum_{i=1}^k\sqrt{t_i}+\delta+o(1).
\end{align*}
The first line uses $\E|S|\sqrt\tau=\sqrt p\,\E_*\sqrt\tau$.
Use $\E SD\le1$, send $p$ to zero first, and then let the grid
refine and $\delta,\xi$ decrease to zero. The resulting coefficient
is $\sqrt2\int_0^1\sqrt t\,\dd t=2\sqrt2/3$.

For the lower bound draw a uniform group $i\in\{1,\ldots,k\}$ at
time zero. In group $i$ let $A$ be the top $p$ event for
$B_{t_{i-1}}/\sqrt{t_{i-1}}$, using a seed event for $i=1$.
Set $D=S=\1_A/\sqrt p$. Before step $j$, groups through $j$
are already decided and taking zero on the remaining groups gives
squared error at most $1-t_j$. The total second moment is one.
For the standard normal density $\varphi$ and upper $p$ quantile
$z_p$, the gain $\E SZ$ is
\[
         \frac{\varphi(z_p)}{\sqrt p}\,
                    \frac1k\sum_{i=1}^k\sqrt{t_{i-1}} .
\]
The normal tail asymptotic gives $\varphi(z_p)\sim p\sqrt{2L}$.
Refinement proves attainment of the coefficient. Theorem~\ref{th:main}
transfers these bounds to the restricted experiments.

\subsection{Full access and a fixed witness law}

For the unrestricted upper bound take $k=\lfloor pn\rfloor$, $p_n=k/n$,
and let $\mathcal W$ consist of vectors $w\in\R^n$ supported on
$k$ entries with values $\pm k^{-1/2}$ there. The maximum of $F_{p_n}$
over directions equals $\max_{w\in\mathcal W}\|X^\top w\|/\sqrt n$.
Replacing $p$ by $p_n$ costs $o_p(1)$ for fixed $p$, uniformly over
directions, by the operator norm bound and $L^2$ convergence of the
normalized indicator weights on the quantile interval. For each $w$,
$\|X^\top w\|^2$ has the $\chi^2_d$ law, so for $s>0$ the upper tail
at $d(1+s)$ is bounded by $\exp(-n I_n(s))$, where
\[
             I_n(s)=\tfrac12 u_n^2(s-\log(1+s)).
\]
At length $\sqrt n(u_n+\beta\sqrt H)$ this exponent divided by $nH$
is $\beta^2+O_u(\sqrt H)$ for fixed bounded $\beta>0$.
Since $n^{-1}\log|\mathcal W|\le H+O(p)+o_n(1)$, the union bound
works for any $\beta>1$ and sufficiently small $p$.

\begin{proposition}[Explicit unrestricted fits]\label{prop:fit}
Fix $0<\beta<1$. For all sufficiently small fixed $p>0$, put
$a=u+\beta\sqrt H$. The law
\begin{equation}\label{eq:explicit}
 \nu_{p,\beta}=(1-p)\N(0,1)+
        \tfrac p2\N(a/\sqrt p,1)+\tfrac p2\N(-a/\sqrt p,1)
\end{equation}
belongs to $\cU_1(u)$.
\end{proposition}
\begin{proof}
Take $s=s_n=(1+\beta\sqrt H/u_n)^2-1$. For each $w$ set
$q_w=X^\top w/\|X^\top w\|$, defined arbitrarily at zero.
Call $w$ successful if $\|X^\top w\|^2\ge d(1+s)$ and the empirical
law of $Xq_w$ is within a prescribed $\epsilon>0$ of \eqref{eq:explicit}
in $W_2$. For $w$ uniform on $\mathcal W$ independently of $X$,
\begin{equation}\label{eq:single}
      \PP\{w\text{ successful}\}=\exp(-n I_n(s)+o(n)).
\end{equation}
Indeed the chi-square upper tail has this rate by its density and
Stirling's formula, and conditional on the tail the length divided
by $\sqrt n$ tends to $a$ by the strictly increasing rate. Conditional
on $w,X^\top w$ the array $Xq_w$ has law
$w\|X^\top w\|+(I-ww^\top)G$ for a fresh standard Gaussian column $G$.
The removed component costs $o_p(1)$ in normalized norm. The length
event leaves $w$ uniform and the two signs have limiting frequencies
$p/2$ each, proving the claim by the law of large numbers in each group.

\lead{Pair cost.}
For two fixed choices with overlap $\rho=w^\top w'$ let $z=\rho^2$.
Their Gaussian columns $X^\top w,X^\top w'$ have coordinate correlation
$\rho$. Apply the exponential bound to half their sum of squared lengths
with parameter $\lambda=s/((1+s)(1+z))$. For small $p$, $s\le1/2$,
so $\lambda(1+|\rho|)<1$. The joint success probability is at most
$\exp(-nJ_n)$ where
\[
 J_n=u_n^2\left(\lambda(1+s)+\log(1-\lambda)
            +\tfrac12\log\left(1-\frac{z\lambda^2}{(1-\lambda)^2}\right)
        \right).
\]
The bound remains valid at $|\rho|=1$ by the same Gaussian moment
formula. We need an error proportional to $z$ even for very small
overlaps. Put $x=sz/(1+z)$ and $y=zs^2/(1+z+zs)^2$. Then
\begin{equation}\label{eq:paircost}
 \frac{2I_n(s)-J_n}{u_n^2}
  =x-\log(1+x)-\tfrac12\log(1-y)
  \le \frac{x^2}2+\frac{y}{2(1-y)}
  \le \frac{s^2 z}{2(1+z)} .
\end{equation}
For the last step use $(1+z+zs)^2-zs^2\ge(1+z)^2$.
The saving in the exponent $n(2I_n(s)-J_n)$ is thus at most
$(ds^2/4)\,\kappa(|\rho|)$, where
$\kappa(t)=2t^2/(1+t^2)$.

\lead{How often two choices overlap.}
For independent uniform choices we claim the finite bound
\begin{equation}\label{eq:overlap}
       \PP\{|\rho|\ge t\}\le 2\exp\big(-k(L-1)\kappa(t)\big)
                    \qquad (0\le t\le1).
\end{equation}
Fix the first signed support. Conditional on the second support,
$k\rho$ is a sum of independent fair signs on the intersection.
Consequently for real $v$,
\[
  \E\exp(vk\rho)\le (1+p_n(\cosh v-1))^k
                      \le \exp\big(kp_n(\cosh v-1)\big).
\]
Indeed each site of the first support contributes a factor $1$ plus
$\cosh v-1$ times its inclusion indicator. Expand the product. The
probability of including any given $j$ sites is
$\prod_{i=0}^{j-1}(k-i)/(n-i)\le p_n^j$, and all coefficients
are nonnegative.

Take $b=2t/(1+t^2)\in[0,1]$ and $v=bL$. The power series gives
$\cosh(bL)-1\le b^2(\cosh L-1)$. Since $p_n e^L\le1$,
\[
 p_n(\cosh v-1)\le b^2/2\le\kappa(t),\qquad
 vt=L\kappa(t).
\]
Exponential Markov bounds with both signs give \eqref{eq:overlap}.
The uniformity down to $t=0$ is important because $p$ is fixed when
the dimensions grow.

\lead{From rare success to a fit.}
Let $C_X$ be the fraction of successful choices. For sufficiently small fixed $p$ and large $n$ we have
$ds^2/4\le k(L-1)$. Indeed after division by $nH$ the two sides
tend to $\beta^2(1+\beta\sqrt H/(2u))^2$ and $1-1/L$ respectively.
For each possible absolute overlap $t$, multiply the upper bound
on joint success by \eqref{eq:overlap}. The saving cancels, giving
\[
 \E C_X^2\le 2(k+1)\exp(-2nI_n(s)),
\]
since the possible values are $0,1/k,\ldots,1$.
By \eqref{eq:single} and Cauchy--Schwarz the probability that $C_X>0$
is at least $\exp(-o(n))$. The minimum distance of a projected
empirical law to \eqref{eq:explicit} is $1/\sqrt n$-Lipschitz in $X$
by rowwise coupling. Gaussian concentration therefore puts that minimum
below $2\epsilon$ with probability tending to one. Since $\epsilon$
was arbitrary, this proves the proposition.
\end{proof}

Couple the mixture with $S$ equal to the signed component indicator
divided by $\sqrt p$. This gives $F_p(\nu_{p,\beta})\ge a$.
Letting $\beta\uparrow1$ proves the unrestricted lower bound in
Theorem~\ref{th:sparse}. The sample upper bound transfers to fixed laws
by Lipschitz continuity. In particular each fixed $2\sqrt2/3<\beta<1$
gives explicit separating laws for all sufficiently small $p$.

For $r>1$ take a scalar fit using the first $d-r+1$ columns and append
the remaining coordinate directions. The resulting law approaches
$\nu_{p,\beta}\otimes\N(0,I_{r-1})$. Indeed conditional on the scalar
fit the extra columns are independent standard normals. Bounded test
averages concentrate about the corresponding product integrals and
the second moments converge. Conversely each first marginal under
either restriction is confined to $\cL_1(u)$ by applying
Theorem~\ref{th:main} to the returned first axis. Applying the
constructive part of that theorem to any proposed restricted law
therefore forces its first marginal into the closed scalar region.
This proves strict inclusion in all ranks.

\section{Scope of verification}

The \href{https://github.com/joshnunley/projection-access/tree/v2.0.0}{Lean companion}
contains Lean~4 proofs of Theorems~\ref{th:main}, \ref{th:rounds},
\ref{th:sparse} and~\ref{th:prices} and of
Proposition~\ref{prop:fit}. The one exception
is the count of $O(nd)$ real operations in Theorem~\ref{th:main}, which
rests on the written proof. No result of another paper is assumed, and
Lean reports only its three standard axioms.

For Theorem~\ref{th:main} this covers both experiments. Confinement is
proved for noise-stable procedures with a seed and, with the exponential
bound, for adaptive scalar measurements. The converse is proved with one
deterministic procedure that uses a constant number of matrix products,
is Lipschitz on sets of probability tending to one, satisfies
\eqref{eq:NS} and can be run with $o(nd)$ scalar measurements. For
Theorem~\ref{th:sparse} it covers the two limits, the strict inclusion
and all the sample statements.

The formal proofs take a different route in several places. In
Section~\ref{sec:products} they expose one direction at a time instead of
blocks and obtain uniformity by compactness. The simulation theorem of
\citet[Theorem~10]{zsq} is proved in the companion, without explicit
rates and by a different argument, first written for the
\href{https://github.com/joshnunley/multiclass-margins}{companion of a
paper on multiclass margins}. For noise-stable procedures Lean averages
the frame over fresh noise and uses the inequality of Maurey and Pisier,
where Section~\ref{sec:stability} truncates a Hermite expansion and uses
hypercontractivity. It builds the tree at finite dimension, without weak
limits. In place of the interpolation of Section~\ref{sec:rotation} it
moves the Gaussian field in many small steps and derives the positivity
of overlaps by Gaussian integration by parts. For the algorithm Lean
proves a stronger bound than Section~\ref{sec:construction}. On the
successful set two frames differ by at most a constant times
$\|\Delta X\|_{\op}/\sqrt n$. Noise stability then follows without the
extension theorem. In Section~\ref{sec:sparse} the timing estimate is
proved on a finite schedule, without Brownian motion. The formal proofs
therefore check the theorems, but not every step of the arguments above.

Theorem~\ref{th:prices} is proved in both directions, with one sequence
of displacements for all prices. That proof follows the text of
Section~\ref{sec:prices} and was first written for the
\href{https://github.com/joshnunley/empty-bands}{companion of a paper on
empty bands}. The comparison with unrestricted fitting in that section is
quoted from \citet{full}. No simulation or numerical optimization is
needed.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex contributed to the
mathematical arguments, proofs, writing and technical reviews. Codex
(GPT-6) developed the first version of the companion. Claude (Anthropic)
formalized Theorems~\ref{th:main}, \ref{th:rounds}, \ref{th:sparse}
and~\ref{th:prices} in Lean, working from the written proofs by OpenAI Codex (GPT-6). For the
theorem of Zhang and Sun, Claude found and formalized a different proof.
Automated review does not constitute independent human verification.

\end{document}